\documentclass[11pt,a4paper]{article}
\usepackage[margin=0.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Op}{\operatorname{Op}^{\rm W}_h}
\newcommand{\sech}{\operatorname{sech}}

\title{Weyl operators for recovered nonlinear null-cone profiles:\\a fixed-momentum fibre construction}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}\setlength{\emergencystretch}{2em}
We construct genuine Weyl operators for the nonlinear recovered geodesic position and velocity profiles in a restricted two-polarization null-cone sector. At fixed nonzero cyclic momentum, the first coordinate is essentially self-adjoint on compact smooth tests. Both velocity symbols define symmetric closable operators on the same domain, and the self-adjoint position family is strongly differentiable there away from zero geodesic time. A positive log-moment representation controls the off-diagonal position kernel and yields bounded mixed momentum derivatives, which suffice for a vanishing cutoff commutator and a deficiency-space proof. The second velocity has additional exponential kernel decay through both strong and weak wall regimes. The uncut spectral exponential sandwich required for the focusing product remains unresolved.
\end{abstract}

\section{Exact recovered profiles and operator question}

The hyperbolic target of the two conformal shape coordinates in Chandrasekaran's null-cone chart \cite[Eqs.~(4.17)--(4.18)]{Chandra} is
\[
 \bar q=\begin{pmatrix}e^{z^1}&e^{z^1}z^2\\
 e^{z^1}z^2&e^{-z^1}+e^{z^1}(z^2)^2\end{pmatrix},
 \qquad \mathsf g(dz,dz)=(dz^1)^2+e^{2z^1}(dz^2)^2.
\]
The primary uses the Weyl quantization of recovered profiles and an ordered velocity product involving the operator exponential of the first coordinate. Classical conservation of geodesic speed does not automatically identify that product with the quantization of the conserved scalar. We address the prerequisite operator question for the actual nonlinear profiles on one restricted classical sector, quantized after restriction.

Fix round corner density $R^2\epsilon_0$, $\int\epsilon_0=4\pi$, and positive outer cut $0<\epsilon<1$. Set $\ell=1-\epsilon$. On the punctured sphere choose a smooth round frame for the above matrix, and a nonnegative smooth taper $\chi$, zero on an open cap and constant positive on a plateau, normalized by $\int\chi^2\epsilon_0=1$. The recovered metric is round in the zero cap, so the frame need not extend to its omitted point. On the symmetric characteristic triangle $r,l\ge0$, $r+l\le\ell$, use both polarizations of the normalized constant half-side mode $f_0=\sqrt{2/\ell}$. The prescribed side data are $Q^\alpha=cq^\alpha,\ P_\alpha=cp_\alpha$, $c=c(y)=\chi(y)f_0$. Here $P$ is a covector. The half-side canonical one-form $\int\epsilon_0\int_0^{\ell/2}P_\alpha\delta Q^\alpha dr$ equals $\sum p_\alpha\delta q^\alpha$.

For $w=1-r-l$ the covariant characteristic equation and side momentum in \cite[Eqs.~(A.43)--(A.46)]{Chandra} are
\[
 \nabla_r\partial_l Z=\frac{\partial_r Z+\partial_l Z}{w},
 \qquad
 P_\alpha=\frac{\epsilon^2R^2}{16\pi G_N}
 \mathsf g_{\alpha\beta}(Q)(\partial_r+\partial_l)Z^\beta\big|_{w=\epsilon}.
\]
The constant side data give the solution independent of $r-l$:
$\nabla_w Z_w=-2Z_w/w$, $Z(\epsilon)=Q$ and
$\epsilon^2 Z_w(\epsilon)=-\kappa\mathsf g(Q)^{-1}P$, with $\kappa=8\pi G_N/R^2$.
Indeed this solves the characteristic Cauchy equation with precisely the side data; smooth uniqueness and hyperbolic completeness give the recovered profile throughout the triangle. In parameter $\tau=\kappa(w^{-1}-\epsilon^{-1})$ it is a geodesic with initial velocity $\mathsf g(Q)^{-1}P$.

At a fixed positive $c$, use scaled local variables $x=Q^1$, $a=P_1$, $b=P_2$; their effective Weyl parameter is $h=\hbar c^2>0$. Since the recovered first profile and both velocity symbols do not depend on the cyclic initial $Q^2$, Fourier transformation in the second canonical coordinate yields the real momentum label $b$. We fix $b\ne0$ and work on $L^2(\R,dx)$, not a full normalizable sharp-momentum vector. We use $\tau$ of either sign with $0<|\tau|<\infty$, including the physical negative parameter.

Write $X$ and $Y_{\rm geo}$ for recovered target coordinates, with $A=\partial_\tau X$, $B=\partial_\tau Y_{\rm geo}$. The exact geodesic equations give
$X'=A$, $A'=b^2 e^{-2X}$, $B=b e^{-2X}$, and conserved speed $K^2=A^2+b^2e^{-2X}=a^2+b^2e^{-2x}$. Since $(e^X)''=K^2 e^X$, put
\begin{align}
 m&=|b| e^{-x},\quad t=|\tau|,\quad u=\operatorname{sgn}(\tau)a,\quad K=\sqrt{u^2+m^2},\\
 D&=\cosh(tK)+(u/K)\sinh(tK),\quad s=tK+\operatorname{arsinh}(u/m),\notag\\
 X&=x+\log D,\quad A=\operatorname{sgn}(\tau)K\tanh s,\quad
 B=\frac{K^2}{b}\sech^2s=\frac{m^2}{bD^2}.              \label{eq:profiles}
\end{align}
These are the true recovered symbols, using $D=(m/K)\cosh s$. Actual area-coordinate derivatives differ by the real scalar $-\kappa/v^2$. In particular $B$ is \emph{not} prescribed as a function of the quantum first coordinate.

\begin{theorem}\label{thm}
Fix $h>0$, $b\ne0$, and $\tau\ne0$ finite. The real symbols in \eqref{eq:profiles} have genuine symmetric, densely defined, closable Weyl realizations on $C_c^\infty(\R)$. The operator of $X$ is essentially self-adjoint there; denote its closure by $\widehat X(\tau)$. On the same compact-test domain the family $\widehat X(\tau)$ is strongly differentiable at every $\tau\ne0$, with derivative $\Op(A)$. Moreover the actual $B$ kernel at midpoint $z$ and difference $d$ satisfies, with $m_z=|b|e^{-z}$ and $L_m=1+\log_+(1/m)$,
\begin{align}
 |K_B(z,d)|&\le C L_{m_z}^3 e^{-\pi|d|/(4th)},\label{eq:weakmain}\\
 |K_B(z,d)|&\le C(1+m_z^2)e^{-c_t m_z-m_z|d|/(2h)}
       \quad(m_z\ge M_t),                                \label{eq:strongmain}
\end{align}
for finite positive constants at fixed parameters. The bounds include the actual moving weak-wall transition.
\end{theorem}
The theorem is an operator realization of three exact recovered symbols. It does not assert essential self-adjointness of the velocities, a common domain for the uncut product $\exp(\widehat X)\overline{\Op(B)}$, or density of the angularly integrated clock form. It is not a theorem about unrestricted two-polarization quantization or physical devices.

\section{Positive momentum curvature and the Weyl domain of the position}

The identity
\[
 D=\left[\exp\left(t\begin{pmatrix}u&m\\m&-u\end{pmatrix}\right)\right]_{11}
\]
has a useful positive expansion. Expand in off-diagonal transitions around $\operatorname{diag}(u,-u)$. Only $2n$ transitions return to the initial state. Each ordered simplex contributes $m^{2n}\exp(u L)$, where $L\in[-t,t]$ is the difference of durations in the two states. Thus
\begin{equation}
 D=\int_{[-t,t]}e^{u L}d\nu_m(L),\qquad \nu_m([-t,t])=\cosh(mt),
 \label{eq:positive}
\end{equation}
with $\nu_m$ positive. Absolute convergence follows from $e^{t|u|}\sum m^{2n}t^{2n}/(2n)!$.
Logarithmic differentiation with the tilted probability measure gives
\begin{equation}
 |X_a|\le t,\qquad X_{aa}\ge0,\qquad
 \int_\R X_{aa}(x,a)\,da\le2t.                           \label{eq:curvature}
\end{equation}
Here the second derivative is a variance and the integral is the difference of the bounded monotone first derivative at the two ends. No uniform lower bound on $m$ is involved.

With the Weyl convention
\[
 K_F(z,d)=\frac{1}{2\pi h}\int e^{ida/h}F(z,a)\,da,
 \qquad (\Op(F)\phi)(x)=\int K_F((x+y)/2,x-y)\phi(y)\,dy,
\]
the first expression is a momentum Fourier distribution, locally in the midpoint $z$. By \eqref{eq:curvature}, $|X(z,a)-X(z,0)|\le t|a|$; the local distribution is genuine. Distributional Fourier differentiation gives away from $d=0$
\begin{equation}
 K_X(z,d)=-\frac{h}{2\pi d^2}\int e^{ida/h}X_{aa}(z,a)\,da,
 \qquad |K_X(z,d)|\le\frac{ht}{\pi d^2}.                 \label{eq:offdiag}
\end{equation}
This is an ordinary measurable kernel off the diagonal; the full distribution retains all diagonal-supported terms. The bound is uniform over the exponentially strong wall and arbitrarily weak wall.

For local action, on any compact midpoint interval $I$, $m$ lies in a strictly positive compact interval. With $u$ real we have the exact factorization
\begin{equation}
 D=\tfrac12 e^{tK}(1+u/K)(1+e^\lambda),\qquad
 \lambda=-2\operatorname{arsinh}(u/m)-2tK.                \label{eq:split}
\end{equation}
For large $|u|$, $K=|u|+O_I(|u|^{-1})$, also for all positive-order midpoint derivatives of the remainder. For $u\ge0$ the middle factor is separated from zero; for $u<0$ use $1+u/K=m^2/[K(K+|u|)]$. The logarithm is at most logarithmic in $|u|$, with bounded positive-order midpoint derivatives. The ratio term $e^\lambda=(K-u)^2m^{-2}e^{-2tK}$ is polynomial times an exponentially decreasing factor, also after finitely many midpoint derivatives. On bounded $u$ all estimates follow by compactness and $D>0$. This proves, for every $j\ge0$,
\begin{equation}
 |\partial_z^j(X(z,a)-t\langle a\rangle)|
   \le C_{I,j}(1+\log(2+|a|)),\qquad
 \langle a\rangle=(1+a^2)^{1/2}.                        \label{eq:local}
\end{equation}

For $\phi\in C_c^\infty$, introduce a smooth real compact momentum cutoff tending to one. On bounded observation regions, integrating three times in the input variable $y$ in the Weyl integral yields a bound $C(1+|a|)|a|^{-3}$ for the inner integral at $|a|\ge1$, by \eqref{eq:local}. Thus the cutoff tends to a locally uniform function, equal as a distribution to the exact Fourier kernel. For separated supports \eqref{eq:offdiag} gives the ordinary kernel integral, bounded at far $x$ by $C\|\phi\|_1(1+|x|)^{-2}$. The resulting action is in $L^2$, even though $X$ is not polynomially bounded globally in the midpoint. No global $L^2$ convergence of the raw cutoff approximants is needed. Real symbols give Hermitian kernels in compact-test pairings; passing to the local limit gives symmetry. Hence $T=\Op(X)|_{C_c^\infty}$ is densely defined and closable. We next prove its essential self-adjointness.

\section{Uniform mixed derivatives and essential self-adjointness}
\begin{lemma}\label{lem:derivs}
At fixed $t>0$, all mixed midpoint and momentum derivatives of $X_a$ are globally bounded.
\end{lemma}
\begin{proof}
Use $M=m\partial_m=-\partial_x$ and $\partial_u$; the change from $u$ to $a$ contributes only signs. For $K\le1$, the matrix exponential for $D$ is analytic on a compact disk in $(u,m)$ and $D\ge e^{-t}$, giving bounded derivatives even as $m\to0$.
For $K\ge1$, direct differentiation of \eqref{eq:split} gives
\begin{align}
 \partial_u\log D &= t\,u/K+1/K-u/K^2+L(\lambda)\lambda_u,\qquad
 L(q)=\frac{e^q}{1+e^q},\label{eq:deriv}\\
 \lambda_u&=-2/K-2t u/K,\qquad
 M\lambda=2u/K-2t m^2/K.\notag
\end{align}
In particular no inverse of the potentially small $1+u/K$ remains. Homogeneity on the unit semicircle $(u/K,m/K)$ shows that every mixed $M^j\partial_u^k$ derivative of $u/K,m/K$ is bounded by $C K^{-k}$; for $1/K$ it is bounded by $C K^{-1-k}$. This follows by differentiating homogeneous smooth degree-zero and degree-minus-one functions, respectively: $M$ preserves degree, $\partial_u$ lowers it by one. It applies up to the endpoints $m=0,u/K=\pm1$. Thus all mixed derivatives of the first terms and $\lambda_u$ in \eqref{eq:deriv} are bounded on $K\ge1$; positive-order derivatives of $\lambda$ involving $M$ alone are at most $C(1+m)$, by the formula for $M\lambda$.
For bounded $m$, all positive-order derivatives of $\lambda$ and all derivatives of the real logistic function $L$ are bounded, irrespective of the sign of $\lambda$ at the weak-wall crossover. For $m>2/t+1$, the elementary inequality $|\operatorname{arsinh}(u/m)|\le K/m$ gives $\lambda\le-tK$. Every logistic derivative (including order zero) is then $O(e^\lambda)$, suppressing every polynomial factor of $m$ from the chain rule since $K\ge m$. This proves the uniform bounds for $L(\lambda)$ and completes the proof using \eqref{eq:deriv}.
\end{proof}

\subsection{Small cutoff commutator}
Put $E_k=e^{ikx}$ as a multiplication operator. Exact midpoint translation of the Weyl kernel gives on compact tests
\begin{equation}
 [T,E_k]=E_{k/2}\Op(D_k)E_{k/2},\qquad
 D_k(x,a)=X(x,a+hk/2)-X(x,a-hk/2).
 \label{eq:translate}
\end{equation}
This identity is Fourier translation of the actual kernel distribution, including diagonal terms, not a first-order formal expansion. By Lemma~\ref{lem:derivs} and the fundamental theorem of calculus every mixed derivative of $D_k$ of a fixed finite order is bounded globally by $C h|k|$. The bounded-derivatives Calder\'on--Vaillancourt theorem \cite{CV}, in its Weyl form at fixed $h$, therefore bounds $\|[T,E_k]\|\le C|k|$. It is applied to the bounded symbol $D_k$, not to $X$.

Let $\chi_R(x)=\chi_0(x/R)$ with real $\chi_0\in C_c^\infty$, $0\le\chi_0\le1$, equal to one near zero. Fourier inversion and \eqref{eq:translate} give a bounded extension of the test commutator,
\begin{equation}
 \|[T,\chi_R]\|\le C\int |k|\,|\widehat{\chi_R}(k)|dk
                 \le C_{\chi_0}/R.                     \label{eq:comm}
\end{equation}
The passage through the Fourier integral is justified first in compact pairings by rapid decay of the cutoff transform and polynomial seminorm growth of the modulated compact tests; the operator norm bound is integrable as well. This avoids a divergent absolute inverse-square-kernel Schur integral near the diagonal.

\subsection{Compact graph localization}
\begin{lemma}\label{lem:graph}
If $v\in L^2$ is compactly supported and $Tv\in L^2$ distributionally (defined by testing against $T\phi$), then $v$ belongs to the graph closure of $T$.
\end{lemma}
\begin{proof}
Choose bounded intervals $I\subset U$ with the support strictly inside $I$ and $I$ positively separated from the complement of $U$. Choose compact smooth $0\le\zeta\le1$, equal to one on all midpoints of $U\times I$. Define
\[
 Y_0(x,a)=t\langle a\rangle+r(x,a),\qquad
 r=\zeta(x)(X(x,a)-t\langle a\rangle).
\]
By \eqref{eq:local}, $r$ is compact in midpoint and its derivatives of any finite order in $x$ are bounded by $C_j\langle a\rangle^{1/2}$. Integrating its partial Fourier transform by parts in $x$ gives
$|\widehat r(k,a)|\le C_N\langle k\rangle^{-N}\langle a\rangle^{1/2}$ for arbitrarily large $N$.
In ordinary Fourier variables $\xi,\eta$ the Weyl kernel of $\Op(r)$ uses
$\widehat r(\xi-\eta,h(\xi+\eta)/2)$, up to fixed normalization. For $s=0,1/2$, weighting this kernel for $H^s\to H^{s-1/2}$ gives a bound
\[
 C_N\langle\xi\rangle^{s-1/2}\langle\eta\rangle^{-s}
 \langle\xi-\eta\rangle^{-N}\langle(\xi+\eta)/2\rangle^{1/2}
 \le C'_N\langle\xi-\eta\rangle^{-N+1}.
\]
This follows from $\langle(\xi+\eta)/2\rangle\le C\langle\eta\rangle\langle\xi-\eta\rangle$ and the analogous ratio inequality for the two Sobolev weights. Schur's test then proves the two mappings $L^2\to H^{-1/2}$ and $H^{1/2}\to L^2$ for $R_0=\Op(r)$. No global elliptic parametrix for $X$ has been invoked.

On $U$, $\Op(Y_0)v=Tv$ distributionally, since all relevant midpoints have $\zeta=1$. One may justify this by compact-test approximations to $v$ in $L^2$ supported inside $I$; both distribution pairings are continuous in that norm for fixed tests. Outside $U$, $\partial_a^2Y_0=(1-\zeta)t\langle a\rangle''+\zeta X_{aa}$ has momentum $L^1$ norm at most $2t$ by \eqref{eq:curvature} and nonnegativity. Thus the same separated-support kernel estimate as \eqref{eq:offdiag} proves $\Op(Y_0)v\in L^2$ outside $U$. Combining the two regions gives $\Op(Y_0)v\in L^2$ globally.
The Fourier multiplier identity
\[
 t\langle h D_x\rangle v=\Op(Y_0)v-R_0v,\qquad D_x=-i\partial_x,
\]
first has right side in $H^{-1/2}$, hence $v\in H^{1/2}$; applying the second mapping yields a right side in $L^2$, hence $v\in H^1$. Approximate $v$ in $H^1$ by compact smooth functions supported inside $I$. On $U$ the actions converge in $L^2$ using the auxiliary operator, which maps $H^1\to L^2$. On the complement, the actual kernel \eqref{eq:offdiag} bounds the error in $L^2$ by a constant times the $L^1$ error on the fixed support. Thus the approximants converge in the actual graph norm.
\end{proof}

\subsection{Deficiency spaces}
For a deficiency vector $u$ with $T^*u=\pm i u$, compact-test symmetry and the bounded commutator yield distributionally
\[
 T(\chi_R u)=\pm i\chi_R u+[T,\chi_R]u\in L^2.
\]
This follows by pairing against compact tests, with the commutator skew adjoint as a bounded extension; it does not presume domain invariance. Lemma~\ref{lem:graph} places the compactly supported $\chi_Ru$ in the graph closure of $T$. Taking the imaginary part of its quadratic expectation, which is real by symmetry, gives
\[
 \|\chi_Ru\|^2\le \|\chi_Ru\|\,\|[T,\chi_R]\|\,\|u\|
                 \le C_{\chi_0} R^{-1}\|\chi_Ru\|\|u\|.
\]
Dominated convergence as $R\to\infty$ gives $u=0$. Both deficiency spaces vanish, proving essential self-adjointness on $C_c^\infty$. The realization requires no semiboundedness assumption or choice of extension.

\section{True recovered velocity operators}
Fix the sign of $\tau$ and a compact step interval $0<t_0\le t\le t_1<\infty$. We will prove true Weyl action and strong differentiation with estimates uniform on such an interval. Denote $L_m=1+\log_+(1/m)$.
\begin{lemma}\label{lem:momentum}
The exact symbols $A,B$ in \eqref{eq:profiles} satisfy
\[
 \int|\partial_a^4 A(x,a)|\,da\le C L_m^2,\qquad
 \int|\partial_a^4 B(x,a)|\,da\le C L_m^3,\qquad
 \int|B(x,a)|\,da\le C L_m^3.
\]
Constants may depend on $b,h,t_0,t_1$ but not $m>0$.
\end{lemma}
\begin{proof}
On $K\ge1$, homogeneity gives $|\partial_u^j K|\le C K^{1-j}$, and $s_u=(tu+1)/K$ has all needed derivatives bounded uniformly. Product and chain rules in \eqref{eq:profiles} yield $|\partial_u^j A|\le CK$, $|\partial_u^j B|\le CK^2$ for $0\le j\le4$. If $s\ge\gamma K$ with fixed $\gamma>0$, derivatives of $\tanh s-1$ and $\sech^2s$ are exponentially suppressed. Writing $A_{\rm rem}=A-\operatorname{sgn}(\tau)K$ gives
\[
 |\partial_u^4 A_{\rm rem}|\le CK e^{-2\gamma K},\qquad
 |\partial_u^j B|\le CK^2 e^{-2\gamma K}\quad(j=0,4).
\]
For $K\le1$ use $A=\operatorname{sgn}(\tau)\partial_t D/D$ and $B=m^2/(bD^2)$, smooth compact matrix-exponential expressions with $D\ge e^{-t_1}$, instead of singular-looking $s$. All required derivatives are bounded there.
If $m\ge\max(1,2/t_0)$, then $s\ge t_0 K-K/m\ge t_0K/2$. The remainder bounds are uniformly integrable in $u$, since $K\ge |u|$ and exponential decay absorbs polynomial factors. The leading $\partial_u^4 K$ is bounded by $CK^{-3}$, with integral $O(m^{-2})$.
For bounded smaller $m$, on $|u|\ge C_0 L_m$ choose $C_0$ sufficiently large that
\[
 |\operatorname{arsinh}(u/m)|\le\log(1+2|u|)+\log_+(1/m)
                              \le t_0 |u|/2.
\]
Then $s\ge t_0K/2$ on these tails and the same integrable bounds apply, using $K^{-3}\le|u|^{-3}$. On $|u|\le C_0 L_m$ the whole crossover is retained, with $K\le C L_m$ and interval length $O(L_m)$; integrate the pointwise derivative bounds on $K\ge1$ and the compact-disk bounds on the rest. This proves all three estimates, including both tails and the transition.
\end{proof}

By four momentum Fourier derivatives, the actual off-diagonal kernel of $F=A$ or $B$ is
\[
 K_F(z,d)=\frac{h^3}{2\pi d^4}\int e^{ida/h}\partial_a^4F(z,a)\,da
 \quad(d\ne0).
\]
The lemma, with $L_m\le C_b(1+|z|)$, bounds these kernels by $C(1+|z|)^2/|d|^4$ for $A$, $C(1+|z|)^3/|d|^4$ for $B$. For input supported in a fixed compact interval, their far-$x$ actions are therefore $O((1+|x|)^{-2})$ and $O((1+|x|)^{-1})$, respectively, times the input $L^1$ norm. Both are globally square-integrable tails.

For the local diagonal action, on every compact midpoint region $m$ is bounded above and below, and large $|a|$ gives $s=tK+O(\log(2+|a|))$. Positive-order midpoint derivatives of $s$ there are bounded: $M\operatorname{arsinh}(u/m)=-u/K$, higher derivatives follow by homogeneity, and midpoint derivatives of $K$ are bounded on compact $m$. The functions tanh and $\sech^2$ and their derivatives are bounded on the real axis. Thus through four midpoint derivatives the symbols are bounded by $C_I(1+|a|)^2$; bounded $a$ follows by compact smoothness. Four integrations by parts in $y$ on compact tests give the integrable momentum majorant $C_I |a|^{-4}(1+|a|)^2$ for $|a|\ge1$. As for $X$, the ordinary momentum cutoff Weyl action converges uniformly locally and realizes the exact distribution. The separated tails then give the global $L^2$ action. The real symbols give Hermitian compact-test pairings and thus both operators are densely defined symmetric closable on $C_c^\infty$.

For strong differentiation fix $\tau\ne0$ and small $\delta$ so the step interval remains as above. The exact classical fundamental theorem gives
\[
 F_\delta=\frac{X(\tau+\delta)-X(\tau)}{\delta}
          =\int_0^1 A(\tau+\theta\delta)\,d\theta .
\]
The derivative estimates and momentum-integrability bounds for $A$ hold uniformly for $F_\delta$ as well. The local Weyl action of $F_\delta$ equals the difference quotient of the actual $\widehat X$ actions on compact tests (linearity of the distribution action). Its local $L^2$ convergence to $\Op(A(\tau))$ on each such test follows by smooth convergence of the symbols and their midpoint derivatives at fixed arguments, using the four-integration-by-parts integrable majorant. Its far tails are uniformly $O((1+|x|)^{-2})$ times the input $L^1$ norm. Hence on the full coordinate line
\[
 \lim_{\delta\to0}
 \left\|\frac{\widehat X(\tau+\delta)\phi-\widehat X(\tau)\phi}{\delta}
                      -\Op(A(\tau))\phi\right\|_2=0,
 \qquad \phi\in C_c^\infty .
\]
This is actual strong differentiation at nonzero geodesic time, not merely differentiation of formal symbols. No differentiability on varying maximal domains, at $\tau=0$, or strong differentiation of an independently constructed $Y_{\rm geo}$ operator is asserted.

\section{Analytic kernel strengthening for the second velocity}

At fixed midpoint $z$, $B$ is momentum integrable by Lemma~\ref{lem:momentum}. The exact positive representation \eqref{eq:positive} extends to complex $u=v+i\eta$ and gives
\[
 \operatorname{Re}D(v+i\eta,m)\ge \cos(\pi/4)D(v,m)>0
        \quad (|\eta|\le\eta_0=\pi/(4t)).
\]
Hence $|B(v+i\eta,m)|\le2|B(v,m)|$ on this strip without discarding either exponential in the weak-wall transition. Moving the actual ordinary Fourier integral to $\operatorname{Im}u=\eta_0\operatorname{sgn}(d\,\operatorname{sgn}\tau)$ gives \eqref{eq:weakmain}; the vertical ends vanish by the real-axis exponential tail of Lemma~\ref{lem:momentum} and the strip bound. The factor $1/h$ in the Fourier phase is essential.

For large $m$ a wider strip is available. If $|\eta|\le m/2$, then
\[
 \operatorname{Re}(u^2+m^2)\ge v^2+3m^2/4,\quad
 \operatorname{Re}K\ge\sqrt{v^2+3m^2/4},\quad
 |K|,|K\pm u|\le C\sqrt{v^2+m^2}.
\]
The square root on this strip has positive real part and $(K+u)(K-u)=m^2$. The exact two-exponential splitting gives
\[
 D=\tfrac12 e^{tK}(1+u/K)(1+R_1e^{-2tK}),\qquad
 R_1=(K-u)^2/m^2.
\]
Uniformly in real $v$ the ratio is bounded by
$C(1+v^2/m^2)e^{-2t\sqrt{v^2+3m^2/4}}$, smaller than $1/2$ for $m$ sufficiently large. This follows by scaling $|v|/m$ and bounding the square root below by a fixed positive multiple of $m+|v|$. Thus $D$ is zero-free throughout the wider strip. Moreover
\[
 |1+u/K|=\frac{m^2}{|K|\,|K-u|}\ge C^{-1}\frac{m^2}{v^2+m^2},
\]
whence
\[
 |B(v+i\eta,m)|\le C\frac{(v^2+m^2)^2}{|b|\,m^2}
                          e^{-2t\sqrt{v^2+3m^2/4}} .
\]
Integrating in $v$ gives $C_{b,t}(1+m^2)e^{-c_tm}$ uniformly on this strip. Shifting to $\eta=(m/2)\operatorname{sgn}(d\,\operatorname{sgn}\tau)$ is now legal; vertical ends vanish by the same exponential estimate. This proves \eqref{eq:strongmain}, completing Theorem~\ref{thm}.

For compact support $|y|\le R_0$ these estimates concern the true midpoint $z=(x+y)/2$. For $x\to+\infty$, $L_m\le C(1+x)$ gives the actual upper tail $C_\phi(1+x)^3 e^{-\eta_0 x/h}$. For $x=-r\to-\infty$, the midpoint mass is $|b|e^{r/2-y/2}$, so \eqref{eq:strongmain} yields
\[
 |(\overline{\Op(B)}\phi)(-r)|
 \le C_{\phi,R_0}(1+e^r)\,e^{-\beta_{R_0}r e^{r/2}}
\]
for sufficiently large $r$ and some $\beta_{R_0}>0$. The inner exponential involves $r/2$, not $r$, because the actual Weyl kernel uses the midpoint. These bounds improve the polynomial tails without presuming a pointwise approximation to a spectral exponential.

\section{The remaining spectral product}
The primary's ordered positive focusing term in this sector would require, among other issues, a densely defined form $\|e^{\widehat X}\,\overline{\Op(B)}\psi\|^2$ at fixed parameter. Essential self-adjointness of $\widehat X$ yields an individual positive spectral exponential, but the separate dense derivative domain does not ensure density of the composition domain
\[
 \{\psi\in\operatorname{Dom}\overline{\Op(B)}:
                  \overline{\Op(B)}\psi\in\operatorname{Dom}e^{\widehat X}\}.
\]
Our kernel estimates are coordinate-space estimates for a derivative operator, not spectral projection estimates for the nonlocal $\widehat X$. For example, for a compact test $\phi$ they control all polynomial powers of the wall function $m(x)$ on the negative tail, with a stretched-superexponential weight. They do not by themselves give a bound with weight $\exp(\gamma e^{|x|})$ there, nor is such a position weight proved equivalent to the true spectral domain. The exact required criterion for $v=\overline{\Op(B)}\phi$ is $\int e^{2\lambda}d\mu_v^{\widehat X}(\lambda)<\infty$; an actual high-positive-energy projection tail $\|\mathbf1_{[E,\infty)}(\widehat X)v\|^2\le C_\phi e^{-(2+\delta_\phi)E}$, $\delta_\phi>0$, on a dense compact-test subset would suffice, but none is established here. Equivalently the spectral range condition is $v=e^{-\widehat X}g$ for $g\in\operatorname{Dom}e^{-\widehat X}$. No bounded inverse exponential is presumed. Even density of the composition alone would not establish closability; density of the natural adjoint-composition domain is a separate sufficient condition.

The present construction therefore supplies well-defined individual recovered profile and velocity operators and a rigorous local-in-time derivative relation. It does not substitute $b e^{-2\widehat X}$ for the true $\Op(B)$ or identify the primary's ordered product with quantization of the conserved classical speed. No full angular-clock domain, full gravitational quantization or physical device inference follows.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation.

\end{document}